\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\input{glyphtounicode}
\usepackage[utf8]{inputenc}
\usepackage{amssymb}
\usepackage[hmargin=1.1in,vmargin=1in]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\eps}{\varepsilon}
\newcommand{\Ex}{\mathbf E}
\newcommand{\Pro}{\mathbf P}
\newcommand{\one}{\mathbf 1}
\newcommand{\cE}{\mathcal E}
\newcommand{\cP}{\mathcal P}
\newcommand{\lean}[1]{\texttt{#1}}

\title[Near misses among lattice paths can stay secret]{Near misses among lattice paths can stay secret}
\author{Chris Ozols}
\date{January 1, 2027}

\begin{document}

\begin{abstract}
Give each point of a square grid a random reward. Walk from the lower left corner to the upper right, one step right or up at a time. The path with the highest total reward wins. Its closest rivals typically follow it except for a few short detours whose costs add.

On the grid $\{0,\ldots,n\}^2$ for integers $n\ge1$, the rewards are independent exponentials of mean one. Both endpoints count. A fixed order breaks ties. Count each path once at $n$ times its loss to the winner. As $n\to\infty$, this measure converges in law for the vague topology on $[0,\infty)$ to the counting measure of all finite subset sums of a rate-$1/2$ Poisson process on $(0,\infty)$, including zero. This answers After42's question math-19.

Someone who sees the whole grid hides at most $k_n$ rewards and publishes their locations, all other rewards, the winner and its score. Even so, the record can reveal asymptotically nothing about the scaled losses in any fixed window $[0,K]$, $K>0$. We compare the joint law of the record and this list of losses with the product of the record law and the limiting law of the list. One sequence of deterministic Borel rules can make the total variation distance tend to zero for all such windows if and only if the nonnegative integer budgets $k_n$ tend to infinity, however slowly. The rules can leave the entire winner visible. With at most $k$ hidden rewards the distance is at least $\Pro\{\mathrm{Poisson}(K/2)>k\}$ for every $n\ge1$, even without the score.

For fixed $c>0$, draw a path with probability proportional to the exponential of $cn$ times its score. The winning probability averaged over the grid tends to $2^{-1/(2c)}$. We give the limiting Laplace transform of the log ratio of total weight to winning weight. The mean log ratio tends to $\pi^2/(24c)$.
\end{abstract}

\maketitle

\section{Introduction}

Imagine a square grid with a random reward at every point. Walk from the lower left corner to the upper right, moving one step right or up at a time. The path that collects the most wins. We ask how far behind its closest rivals finish and what their paths look like. Doubling the side length of a large grid roughly halves the typical winning margin. The closest rivals usually follow the winner except for a few short detours. Each detour can be taken or skipped independently of the others, and the costs add.

Now suppose someone who sees the whole grid tells you which path won, its score and every reward but a few. You are even told which rewards are missing. With a fixed bound on the number missing, the chance of learning something about how close the rivals came stays positive as the grid grows. If the number that may be withheld tends to infinity, however slowly, the observer can choose the missing rewards so that in the limit you learn nothing about those margins (Theorem~\ref{th:hide}).

After42~\cite{A,AR} asked for the law of these losses to understand when a path drawn at low temperature is the winner. At inverse temperature $cn$, a path that falls short by $x/n$ has weight $e^{-cx}$ relative to the winner. Martin, Sly and Zhang~\cite{MSZ} had determined the limiting local environment along the winner. Kurkova~\cite{K} had proved Poisson laws near prescribed energies in directed polymers.

\subsection*{Model}
For each integer $n\ge1$ give the vertices $v$ of $V_n=\{0,\ldots,n\}^2$ independent exponential rewards $w_v$ of mean one. Let $\cP_n$ be the set of all paths from $(0,0)$ to $(n,n)$ with steps $(1,0)$ or $(0,1)$. We write
\[
 H(\pi)=\sum_{v\in\pi}w_v,\qquad L_n=\max_{\pi\in\cP_n}H(\pi),\qquad
 x_\pi=n(L_n-H(\pi)),\qquad \cE_n=\sum_{\pi\in\cP_n}\delta_{x_\pi}.
\]
Both endpoints count. The winner $\gamma$ is the first maximizer in a fixed order. Ties have probability zero by conditioning on a reward where two paths differ. We also allow $n=0$ in the rules and sampling formulas, with just one path. All four theorems use this model.

\begin{theorem}\label{th:spectrum}
In the square model let $f=(f_1,\ldots,f_d)$ be a finite family in $C_c([0,\infty),\R)$.
Choose $K$ strictly above all the supports by setting
\[
 K=1+\sup\bigl(\{0\}\cup\{x\ge0:\exists i,\ f_i(x)\ne0\}\bigr).
\]
Let $Q$ be Poisson with mean $K/2$ and, independently of $Q$, let $U_1,U_2,\ldots$ be independent uniform points of $(0,K]$.
As $n\to\infty$, the vector $\int f\,d\cE_n$ converges in law to
\[
 Z_f=\sum_{S\subseteq\{1,\ldots,Q\}} f\Bigl(\sum_{i\in S}U_i\Bigr).
\]
For every Borel set $s\subseteq\R^d$, $\Pro\{\int f\,d\cE_n\in s\}\to\Pro\{Z_f\in s\}$.
\end{theorem}

This answers After42's question affirmatively. Let $\Pi$ be a homogeneous Poisson process of rate $1/2$ on $(0,\infty)$. In the usual random-measure formulation, the convergence in law is equivalent to
\[
 \cE_n \ \Longrightarrow\
 \cE=\sum_{\substack{S\subset\Pi\\ |S|<\infty}}\delta_{\sum_{x\in S}x}
 \qquad(n\to\infty)
\]
for the vague topology on locally finite counting measures on $[0,\infty)$. The empty set gives the atom at zero. Section~\ref{sec:setting} explains the conditional uniform law of Poisson points in a window and Section~\ref{sec:spectrum} explains Kallenberg's test function criterion for vague convergence in distribution.

Number the vertices of $\gamma$ from zero. Let $g_j$ be the least unscaled loss of a path first leaving the winner just after vertex $j$, or $\infty$ if that step is forced.

The following density estimate follows from Martin, Sly and Zhang~\cite{MSZ} and a bound on long detours (Section~\ref{sec:msz}).

\begin{theorem}\label{th:gaps}
In the square model, each $\eps>0$ admits $0<t<\min(1,\eps)$ such that for all large $n$
\[
 \Ex|D_n(t)-1/4|<\eps,\qquad
 D_n(t)=\frac{\#\{0\le j<2n:g_j\le t\}}{2nt}.
\]
\end{theorem}

\begin{remark}[After42~\cite{A}]
For the first points $X_1<X_2<X_3$ of $\Pi$, the first positive atoms of $\cE$ are $X_1,X_2,\min(X_3,X_1+X_2)$. The third equals the sum of the first two with probability $1/2$, since $X_1,X_3-X_2$ are independent exponentials of equal rate.
\end{remark}

\subsection*{Concealment}
Fix $K>0$. Let $X_n^K$ be the multiset of atoms of $\cE_n$ in $[0,K]$ and $\nu_K$ the law of the corresponding multiset for $\cE$. Use the Borel space of sorted finite lists, retaining repetitions. Equivalently, record the counts in all open intervals with rational endpoints. The counts are Borel. An interval containing $[0,K]$ gives the length, and the $i$th entry is the infimum of rational $b$ with at least $i$ points in $(-1,b)$, for $i$ up to this length.

A rule $S$ of budget $k\in\Z_{\ge0}$ is a Borel function of the entire real array $w$ with $S(w)\subseteq V_n$ and $|S(w)|\le k$ on every array. Publish the record
\[
 T=(\gamma,L_n,S(w),(\one_{\{v\notin S(w)\}}w_v)_{v\in V_n}).
\]
Write $T^-$ for the same record with the score field set to zero. For either record $T'$ put
\[
 \Delta_{n,K}(T')=d_{\rm TV}\bigl(\mathcal L(T',X_n^K),\,\mathcal L(T')\otimes\nu_K\bigr),
 \qquad d_{\rm TV}(P,Q)=\sup_{A\ {\rm Borel}}|P(A)-Q(A)|.
\]
By disintegration and Kallenberg~\cite[Lemma~3.4]{TV} applied to the difference of the two probability kernels, this is $\Ex d_{\rm TV}(\mathcal L(X_n^K\mid T'),\nu_K)$.

\begin{theorem}\label{th:hide}
In the square model, let $k_n$ be nonnegative integers. There exist rules of budgets $k_n$ with $\Delta_{n,K}(T_n)\to0$ for every fixed $K>0$ if and only if $k_n\to\infty$. For diverging budgets one can choose a single sequence for all $K$ that hides no vertex of the winner on any array.

For every $n\ge1$, $K>0$ and rule of budget $k$, even one allowed to hide winning rewards, both records satisfy
\[
 \Delta_{n,K}(T')\ge\Pro\{\operatorname{Poisson}(K/2)>k\},
 \qquad T'\in\{T,T^-\}.
\]
Hence convergence to zero for just one fixed $K>0$, with or without the score, forces $k_n\to\infty$.
\end{theorem}

Section~\ref{sec:spectrum} gives $d_{\rm TV}(\mathcal L(X_n^K),\nu_K)\to0$. By the triangle inequality, replacing $\nu_K$ in $\Delta_{n,K}$ by the unconditional law of $X_n^K$ changes the distance by $o(1)$.

\subsection*{Limits of the result}
The construction requires seeing the entire grid before choosing what to hide. The assertion concerns the average over published records on each fixed bounded window. On the whole half-line the distance is always one, since every finite grid has only finitely many paths and the limit has infinitely many atoms almost surely.

\section{Setting and notation}\label{sec:setting}

Write $\delta_y$ for unit mass at $y$. Vague convergence means convergence against continuous tests of compact support. For $K>0$ only points of $\Pi$ in $(0,K]$ can contribute on $[0,K]$, so $\cE$ is locally finite. For the points of $\Pi$ in this window we may take a Poisson number of independent uniforms on $[0,K]$, with mean count $K/2$. Indeed, given the count, the Poisson formula gives multinomial counts on every interval partition with probabilities proportional to length. These partitions determine the law. In particular the points are almost surely distinct.

\subsection*{Detours}
The level of $v$ is $v_1+v_2$. Put $N=2n$. Write $\gamma=(\gamma_0,\ldots,\gamma_N)$. A detour leaves $\gamma$ at $\gamma_j$ and first returns at $\gamma_k$. It skips levels $j+1,\ldots,k-1$ of the winner. Its cost is the sum of the skipped rewards minus the sum on the replacement interior. It is positive almost surely, since we can make just this change. Splitting at all common vertices gives a unique collection of detours for every path, and the costs add. Thus $g_j$ is the smallest detour cost from $j$. For $m\ge1$ integral let $a_j^{(m)}$ be that minimum over detours skipping at most $m$ levels. Empty minima are $\infty$.

\subsection*{Bounds from the exponential density}
We use the argument of After42~\cite{A}. Fix a candidate $\gamma$ and let $R$ be its winning region in the nonnegative orthant. Define all its detours even outside $R$. Freeze all but some selected weights of $\gamma$. At any point of $R$ the joint density in the selected coordinates is at most the conditional probability of $R$. Indeed, increasing any of these weights preserves $R$, and integration over the orthant above the point gives exactly this density. Thus a restriction of volume at most $V$ on every slice has probability together with $R$ at most $V\Pro(R)$. If we also select a weight $z$ off $\gamma$ at the same level as a selected weight $x$ on it, the bound becomes $2V\Pro(R)$. The shifts $(x,z)\mapsto(x+s+r,z+r)$, $s,r\ge0$, preserve $R$ since no path visits both. The Jacobian is one and $\int_0^\infty\int_0^\infty e^{-s-2r}\,ds\,dr=1/2$.

Each finite minimum $g_j$ or $a_j^{(m)}$ is $w_{\gamma_{j+1}}$ plus a function of off-path weights and later winning weights. For distinct starts, requiring such minima to lie in intervals of lengths $h_i$ has probability at most $\prod_i h_i$. We call this the interval bound. To prove it, integrate the selected weights in order of increasing start, then sum over winners. Likewise the least cost of a detour skipping level $i$ has slope one in $w_{\gamma_i}$ if finite. Call $i$ \emph{active at $u$} if some detour of cost at most $u$ skips it. For $u,a>0$ we have
\begin{equation}\label{eq:active}
 \Pro(i\text{ active at }u)\le u,\qquad
 \Pro(j\text{ active at }u,\ g_j\le a)\le ua .
\end{equation}
For the second bound integrate $w_{\gamma_j}$ first, since $g_j$ ignores it.

\section{From the density to the losses}\label{sec:spectrum}

Assume Theorem~\ref{th:gaps}. Take $n\ge1$. We first study small gaps, keeping a record for use in Theorem~\ref{th:hide}. For $t>0$ put $J_t=\{j:g_j\le t\}$. At a nonforced start $j$ let $v_j$ be the successor of $\gamma_j$ that $\gamma$ did not take. Hide the rewards at
\[
 S^t=\{v_j:j\in J_t\}
\]
and write $T^t$ for the full record, without a budget restriction. Each $v_j$ lies at level $j+1$ and differs from $\gamma_{j+1}$. Thus $|S^t|=|J_t|$ and $S^t$ misses $\gamma$ on every real array, including ties. Finite score comparisons with the fixed tie rule make $\gamma$ and $J_t$ Borel, hence also $S^t$ and $T^t$.

\subsection*{Changing one gap}
Take $0<u\le t\le1$. Write $Y$ for the multiset of $ng_j$ at starts in $J_u$, and $Y_j$ for $Y$ with the entry from $j$ omitted if present. Let $U$ be an independent uniform point of $[0,nu]$. For any Borel function $h$ of a nonnegative real, a multiset and a record, with $0\le h\le1$, we claim
\begin{equation}\label{eq:compare}
 \left|\frac1{Nu}\Ex\sum_{j\in J_u}h(ng_j,Y_j,T^t)
      -\Ex[D_n(t)h(U,Y,T^t)]\right|\le5t+u/t .
\end{equation}
Indeed, for $0<a,b\le t$ compare
\[
 I_j(a,b)=\frac1{ab}\Ex\left[\one_{\{g_j\le a\}}\int_0^b
             h(ny,Y_j,T^t)\,dy\right],\qquad
 B_j(b)=\frac1b\Ex\left[\one_{\{g_j\le b\}}h(ng_j,Y_j,T^t)\right].
\]
An absent gap contributes zero. At a nonforced step of a fixed winner, freezing all but $w_{\gamma_{j+1}}$ and $z=w_{v_j}$ gives $g_j=w_{\gamma_{j+1}}-z+C$ for a constant $C$, since every detour from $j$ uses $v_j$. On the winning region, $0\le g_j\le a$ and $0\le z\le t$ have area at most $at$. Thus $\Pro(g_j\le a,z\le t)\le2at$ by Section~\ref{sec:setting}. In $I_j$ discard $z\le t$ and starts $j$ active at $2t$. By~\eqref{eq:active} this costs at most $(2at+2ta)/a=4t$.

Fix the winner and all rewards except $z$, so $x=g_j=A-z$ for a constant $A$. Ignore the null boundary $xy=0$. For $0<x\le a$, $0<y\le b$ change only $z$ to $z'=A-y=z+x-y>0$, since $z>t$. Every detour from $j$ changes cost by $y-x$, giving minimum $y$. A detour from any other start that uses $v_j$ must leave earlier and skip level $j$. Its old cost exceeded $2t$, so its new cost exceeds $t$. All remaining detours keep their costs. By additivity the winner is unchanged. At all other starts, gaps in $[0,t]$ keep their values and larger gaps stay above $t$. Since $j$ stays in $J_t$, both $Y_j$ and the mask are unchanged. The only changed reward is hidden and off the winner, so all visible rewards and $L_n$ agree too. Thus $T^t$ is fixed.

Insert a dummy average over $0<x\le a$ in $B_j(b)$. On each such slice the map $(z,y)\mapsto(z',x)=(A-y,A-z)$ has absolute Jacobian one and is its own inverse. Its image from the retained part of $I_j(a,b)$ lies in the domain of this enlarged integral, with the same test value and density ratio $e^{y-x}\ge e^{-t}$. Images for different winners are disjoint. Hence $B_j(b)\ge e^{-t}(I_j(a,b)-4t)$. For the reverse inequality start in $B_j(b)$, discard $z'\le t$ and activity at $2t$ at cost at most $4t$, and interchange $x,y$. This gives $I_j(a,b)\ge e^{-t}(B_j(b)-4t)$. Both integrals are at most one by the interval bound. Thus they differ by at most $5t$. Average over $j$ with $a=t,b=u$. Replacing $Y_j$ by $Y$ in $I_j$ costs at most $\Pro(g_j\le u)/t\le u/t$, proving~\eqref{eq:compare}.

\subsection*{The Poisson recursion}
Fix $K>0$, put $u=K/n$, $\lambda=K/2$ and first take a constant record $T_*$, ignoring $T^t$. Given $\eps>0$, fix $t$ as in Theorem~\ref{th:gaps}. Multiply~\eqref{eq:compare} by $Nu=2K$, let $n\to\infty$ and then $\eps\downarrow0$. Uniformly for Borel $0\le h\le1$,
\begin{equation}\label{eq:rec}
 \Ex\sum_{z\in Y}h(z,Y\setminus\{z\},T_*)=\lambda\Ex h(U,Y,T_*)+o(1),
\end{equation}
removing just one copy. We show what this implies even for a random record $T_*$ varying with $n$, whenever~\eqref{eq:rec} holds uniformly.

For any Borel test $B(M,r)\in[0,1]$ of a multiset and a record, write $B_q(M,r)$ for its average after adding $q$ independent uniforms on $[0,K]$ to $M$ and keeping $r$ fixed. These averages are Borel by integration, since insertion and sorting are Borel at each size. For fixed $q\ge1$ use
$h(z,M,r)=\one_{\{|M|=q-1\}}B(M\cup\{z\},r)$.
The union adds one copy. The left side becomes $q\Ex[\one_{\{|Y|=q\}}B(Y,T_*)]$. The right side uses $B_1$ at size $q-1$. Iteration gives, uniformly in $B$,
\[
 \Ex[\one_{\{|Y|=q\}}B(Y,T_*)]
 =\frac{\lambda^q}{q!}\Ex[\one_{\{|Y|=0\}}B_q(\varnothing,T_*)]+o(1).
\]
Sum first to a fixed $d$, then let $d\to\infty$. On the left the sum beyond $d$ is at most $\Ex|Y|/d\le2K/d$, and on the right it is bounded by the tail of the exponential series. Let $m(r)=e^{-\lambda}\sum_{q\ge0}(\lambda^q/q!)B_q(\varnothing,r)$. The sum gives
\[
 \Ex B(Y,T_*)=e^\lambda\Ex[\one_{\{|Y|=0\}}m(T_*)]+o(1).
\]
For the test $B(M,r)=m(r)$ we get the same right side. Hence $\Ex B(Y,T_*)=\Ex m(T_*)+o(1)$ uniformly. Here $m(r)$ averages $B$ against an independent copy of $\Pi$ on $(0,K]$. The error is uniform over indicators of arbitrary joint Borel sets, even sets depending on $n$. Thus the distance to the product law tends to zero in total variation.

\subsection*{Counting the paths}
We give After42's argument~\cite{A} that with probability tending to one all detours costing at most $u$ have disjoint closed index intervals. For each winner raise every internal winning weight by $u/m$. The image stays in its winning region and has mass $e^{-(N-1)u/m}$ times the original mass. Every detour skipping more than $m$ levels now costs more than $u$. Summing over winners bounds the probability of any such cheap detour by $2K/m$.

For a given winner there are $O_m(n)$ pairs of distinct detours skipping at most $m$ levels each whose intervals meet. Indeed, the first start has $N$ choices, the second is within $m+1$, and each step string has length at most $m+1$. If the intervals differ, the two nonempty skipped sets differ. Choose a level in exactly one set and a second level in the other set. The two costs as functions of the two winning rewards have determinant $\pm1$. For identical intervals choose a level where the replacements differ and use the winning reward and one replacement reward there. The determinant again has absolute value one. In either case Section~\ref{sec:setting} bounds the probability of both costs in $[0,u]$ together with $R$ by $2u^2\Pro(R)$. Summing gives $O_m(nu^2)$. Take $n\to\infty$ and then $m\to\infty$.

On disjointness each cheap detour is the unique cheap one at its start and realizes that gap. Any subset of these detours can be performed, and splitting the resulting path at common vertices recovers the subset. Conversely, a path of loss at most $u$ uses only cheap detours since all costs are nonnegative. Thus $X_n^K=\Phi_K(Y)$, where $\Phi_K(M)$ lists the sums in $[0,K]$ over subsets of the \emph{indices} of $M$, including the empty subset. Equal sums from different subsets count separately. At each size this map is Borel by finite summation, selection and sorting.

For Theorem~\ref{th:spectrum} choose $K$ strictly above the supports of all tests. Apply the recursion with constant record to the indicator that the vector obtained by summing $f$ over all subset sums lies in $s$. This is Borel at each size, and the exceptional probability tends to zero. This proves the assertion for every Borel $s$. In particular we have convergence in law against each continuous test of compact support, which gives vague convergence in distribution by Kallenberg~\cite[Theorem~4.11, (ii) and (i)]{Kal}. The same conclusion holds in the counting-measure subspace since both laws are supported there (apply the open-set criterion to relative open sets). This proves Theorem~\ref{th:spectrum} given Theorem~\ref{th:gaps}.

\section{Proof of Theorem~\ref{th:gaps}}\label{sec:msz}

We use Martin, Sly and Zhang~\cite{MSZ}, abbreviated MSZ, at density $\rho=1/2$. A gap can depend on distant rewards. We first show how to transfer its frequency to an infinite path by restricting detours to a fixed length.

\subsection*{The infinite path}
Extend the independent rewards to $\Z^2$. Let $\gamma^\infty$ be the semi-infinite geodesic from zero in direction $(1,1)$, the path in this direction whose finite segments maximize reward. We use MSZ, Section~3.1, properties 1, 2, 4 and 5 and Lemma~3.2, for their Busemann function $G$. It has $G(0)=0$ and
\[
 G(v)=\min_{i=1,2} G(v+e_i)-w_v,\qquad e_1=(1,0),\quad e_2=(0,1).
\]
The path takes the minimizing successor. Along any fixed bi-infinite down-right path, increments oriented right or up are independent exponentials of rate $1/2$. Together they are independent of the rewards at sites obtained by subtracting $(a,a)$, $a$ a positive integer, from path vertices.

Stop paths from zero at level $h$ with any endpoint allowed. Use the rewards below $h$ and at level $h$ pay $G(v_*)-G(v)$ at $v$, for a fixed $v_*$ on that level. These terminal rewards are jointly independent of the lower rewards. Indeed they are sums of signed increments on the staircase alternating between levels $h,h+1$, and every lower vertex shifts onto it by some $(a,a)$. They are pairwise distinct almost surely by continuity of the independent increments. Backward recursion gives remaining optimum $G(v_*)-G(v)$ at every earlier $v$, so the winner follows $\gamma^\infty$. At $v=\gamma^\infty_j$ the gap is
\begin{equation}\label{eq:infgap}
 g_j=|G(v+e_1)-G(v+e_2)|.
\end{equation}
We may take $h$ arbitrarily large. Conditional on the terminal rewards the bounds of Section~\ref{sec:setting} apply unchanged for selected levels below $h$. A final detour may now fail to return. It skips the remaining levels and its cost includes the terminal difference. The short minimum $a_j^{(m)}$ still uses only returning detours.

\subsection*{Transfer at a fixed length}
MSZ, Theorems~1.1 and 1.2, give almost sure weak convergence to the same deterministic law for the empirical distributions of the translated field \emph{and path indicator} along the square winner and along the first vertices of $\gamma^\infty$. Their finite endpoint is $(n,n)$. Changing the number of vertices by a bounded amount does not affect bounded averages.

For fixed $m,t>0$ with $m$ integral, the fraction of the first $N$ starts with $a_j^{(m)}\le t$ thus converges in $L^1$ to the same constant $p_m(t)$ in both models. Indeed, omit the last $m$ starts in the square. The first $m+1$ steps determine a finite list of linear costs in nearby weights. Every up-right path between square vertices stays in the square. Bound the indicator above and below by continuous functions of the minimum, falling linearly from one to zero on $[t,t+\eta]$ and $[t-\eta,t]$, respectively. Set both to zero for an empty list or invalid local path pattern. These bounded continuous local tests have convergent averages in $L^1$ by bounded convergence. The interval bound puts their limiting means within $2\eta$ of each other. Letting $\eta\downarrow0$ squeezes the averages to the integral of the indicator under the common law.

Write $A_N(t)$ for the fraction with $g_j\le t$ in either model, so in the square $A_N(t)=tD_n(t)$. In a block of at most $m$ starts beginning at $l$, a start with $g_j\le t<a_j^{(m)}$ has a detour of cost at most $t$ skipping at least the next $m$ levels. These include $l+m$ since $j<l+m\le j+m$. In the square this event is impossible if that level is beyond the interior. In the infinite model take $h>N+m+1$. By~\eqref{eq:active} the probability of any miss in the block is at most $t$. Two specified misses have probability at most $t^2$ by the interval bound for the two gaps. The number $b$ of misses satisfies $b\le\one_{\{b>0\}}+\binom b2$. Partition into $\lceil N/m\rceil$ blocks. It follows in each model that
\begin{equation}\label{eq:miss}
 \limsup_{N\to\infty}\Ex|A_N(t)-p_m(t)|
 \le t/m+(m-1)t^2/2 .
\end{equation}

\subsection*{The rate on the infinite path}
Use the coupling of MSZ, Section~3.3 and Lemma~3.7. In the totally asymmetric simple exclusion process on $\Z$, each bond has an independent rate-one Poisson clock. A ring exchanges a particle on the left with a hole on the right if present. Mark a hole at 0 and a particle at 1. Other sites start independently occupied with probability $1/2$. Whenever the marked particle moves right, shift the mark to the adjacent hole and particle one site right. When the marked hole moves left, shift it one site left.

Label holes increasingly to the right and particles increasingly to the left, starting with both marked labels zero. MSZ couple the exchange time of hole $a$ and particle $b$ to $\max(G(a,b),0)$, taking time zero for labels already crossed. After $j$ moves the marked labels are $(a,b)=\gamma^\infty_j$ and the move time is $\tau_j=G(a,b)$, with $\tau_0=0$. The next exchanges of these two objects are at $G(a,b+1)$ and $G(a+1,b)$, since like objects keep their order. The earlier exchange moves the mark. The later one still takes place in the underlying process. Their time difference is $g_j$ by~\eqref{eq:infgap}.

Let $B(s)$ indicate that at time $s$ both moves are enabled, with a particle just left of the pair and a hole just right of it. Collapsing the pair gives the single second-class particle of MSZ. By their Theorem~1.7 the environment seen from it converges weakly as $s\to\infty$ to their stationary law. In that law the two sides are independent, and by MSZ, Section~2, (2.4) and (2.5), each required neighbor is present with probability $1/4$. This is a cylinder event, so $\Ex B(s)\to1/16$.

Count by $C_N$ the moves among the first $N$ with both options enabled just before the move. The rate of such moves is $2B$, giving
\begin{equation}\label{eq:clock}
 \Ex C_N=2\Ex\int_0^{\tau_N} B(s)\,ds .
\end{equation}
Indeed, partition $[0,T]$ into equal intervals of length $\Delta$ and stop also at $T$. On intervals starting before stopping and with both moves enabled, count rings on the two exterior bonds, of conditional mean $2\Delta$. An error requires two or more rings in a fixed neighborhood of the initial pair of radius $N+4$, since before stopping every bond that can change the relevant sites lies there. The expected error per interval is $O_N(\Delta^2)$ by the second factorial moment of the Poisson count there. Let $\Delta\downarrow0$ using the finitely many local changes up to $T$, then $T\uparrow\infty$ by monotone convergence.

We have $\Ex|\tau_N-2N|=o(N)$. For each of the $N+1$ possible endpoints, use a horizontal leg from zero followed by a vertical leg. Within each leg the increments are independent by the down-right path property. For a rate-$1/2$ exponential $X$ and $|s|\le1/4$,
$\log\Ex e^{s(X-2)}=-2s-\log(1-2s)\le8s^2$
by the power series. For the maximum $M$ of the absolute centered sums over all legs, Jensen's inequality and summation over both signs give
\[
 e^{s\Ex M}\le\Ex e^{sM}\le4(N+1)e^{8Ns^2}\qquad(0<s\le1/4).
\]
Take $s=N^{-1/2}$ for large $N$. Then $\Ex M=o(N)$ and $|\tau_N-2N|\le2M$. Replacing $\tau_N$ by $2N$ in~\eqref{eq:clock} costs $o(N)$, so $\Ex C_N/N\to 4/16=1/4$.

Condition only on the initial configuration and clocks through move $j+1$. Future rings are fresh by independent increments at stopping times (round the time up to a dyadic mesh and use right continuity). If both moves were enabled, the unused exchange remains enabled until its clock rings. Hence the conditional chance of $g_j\le t$ is $1-e^{-t}$. Otherwise the unused exchange first requires a ring one bond farther out to bring a particle or hole next to the waiting object, then a ring on its own bond. The move just made is on the opposite side and cannot supply either ring. Two successive independent rate-one waits fit in time $t$ with probability at most $t^2/2$ by integrating over the triangle. Thus on the infinite path
\[
 0\le\Ex A_N(t)-(1-e^{-t})\Ex C_N/N\le t^2/2 .
\]
Since $0\le t-(1-e^{-t})\le t^2/2$, the limiting upper bound for $|\Ex A_N(t)-t/4|$ there is $t^2/2$. Apply~\eqref{eq:miss} there to bound $|p_m(t)-t/4|$, then in the square to get
\[
 \limsup_{n\to\infty}\Ex|D_n(t)-1/4|
 \le 2/m+(m-1)t+t/2 .
\]
Choose $m$ large and then $0<t<\min(1,\eps)$ small enough to make this less than $\eps$. This proves Theorem~\ref{th:gaps}.

\section{Proof of Theorem~\ref{th:hide}}\label{sec:hide}

\subsection*{A shrinking threshold}
Suppose $s=s_n>0$, $s\to0$ and $ns\to\infty$. We need $\Ex|D_n(s)-1/4|\to0$, whereas Theorem~\ref{th:gaps} gives a fixed $t$. For $\eta>0$ let $f(x)$ be $(x-1/4)/\eta$ clipped to $[-1,1]$. In~\eqref{eq:compare} take $u=s$ and $h(z,M,r)=f(|M|/(Ns))$, splitting into positive and negative parts to double the bound. On the left, replacing $f((|Y|-1)/(Ns))$ by $f(D_n(s))$ costs at most $1/(Ns\eta)$ since $\Ex D_n(s)\le1$. As $|x-1/4|\le\eta+(x-1/4)f(x)$,
\[
 \Ex|D_n(s)-1/4|\le\eta+\frac1{Ns\eta}+2(5t+s/t)+\Ex|D_n(t)-1/4|.
\]
Fix $t$ by Theorem~\ref{th:gaps} with tolerance $\eps$. Taking the upper limit gives at most $\eta+11\eps$. Both are arbitrary.

\subsection*{A diverging budget}
Suppose $k_n\to\infty$. Hide nothing if $n=0$ or $k_n=0$. Otherwise take $r_n=\min(k_n,\sqrt n)$ and $s=r_n/n$. Use $S^s$ unless $|J_s|>k_n$, in which case hide nothing. Since $|S^s|=|J_s|$ and the overflow test is Borel, these rules respect the budget on every array and avoid $\gamma$. They do not depend on $K$. Here $s\to0$ and $ns=r_n\to\infty$. For large $n$, overflow implies $2r_nD_n(s)=|J_s|>k_n\ge r_n$, so its probability is at most $4\Ex|D_n(s)-1/4|\to0$.

Fix any $K>0$. In~\eqref{eq:compare} take $t=s$, $u=K/n$, so $u/t=K/r_n\to0$. Multiplying by $2K$ gives~\eqref{eq:rec} with $T_*=T^s$, with error at most
\[
 2K\bigl(5s+K/r_n+\Ex|D_n(s)-1/4|\bigr)\to0.
\]
For any Borel set $A$ in the space of pairs (record, loss list), apply the recursion to $B(M,r)=\one_{\{(r,\Phi_K(M))\in A\}}$. On the independent side the list has law $\nu_K$. On the grid it equals $X_n^K$ except on the exceptional event of Section~\ref{sec:spectrum}, of probability $o(1)$ independent of the choice of $A$. Enforcing the budget changes each of the joint and product probabilities by at most the overflow probability, using the same grid and the same independent limit sample. Taking the supremum over $A$ proves sufficiency.

\subsection*{A bounded budget}
The lower bound is an elementary dimension count. For either record let $V$ be the rational span of the visible rewards. Test whether some $k+1$ atoms are linearly independent over $\mathbb Q$ modulo $V$. This is Borel by sorting the atoms and testing countably many rational relations with the visible entries. On the grid every scaled loss is an integer combination of rewards. Modulo $V$ these losses lie in the span of at most $k$ hidden numbers, so the event is impossible.

Under the product law, fix the record. Given $|\Pi\cap(0,K]|=q$ for any $q>k$, the first $k+1$ of the independent uniforms used to generate these points occur as singleton sums. Each nonzero rational linear combination has a density, so misses the countable set $V$ almost surely. Taking the countable union over relations proves the lower bound. A bounded subsequence of budgets would keep this bound positive on that subsequence for every $K>0$. This proves necessity.

\section{Drawing a path}\label{sec:draw}

On a given grid give each path $\pi$ weight $e^{bH(\pi)}$. Draw a path in proportion to its weight. The total weight relative to the winner is $R_n(b)=\sum_{\pi\in\cP_n}e^{-b(L_n-H(\pi))}$.

After42~\cite[Section~3.2, example 01]{AR} asks whether $\log R_n(n)$ converges in law to $\sum_{x\in\Pi}\log(1+e^{-x})$ and reports a reduction to local gaps. Its notes~\cite{A} give a tail bound in probability at $c=1$. The constant $\pi^2/24$ appears in the article for a different order of limits. Two attempts there give arguments for $b[f(b)-4b]\to\pi^2/24$ as $b\to\infty$, where the free energy per unit length $f(b)=\lim_{n\to\infty}n^{-1}\Ex\log\sum_\pi e^{bH(\pi)}$ is taken first at fixed $b$. The limits in Theorem~\ref{th:draw} follow directly from Theorem~\ref{th:spectrum} and the uniform bound below.

\begin{theorem}\label{th:draw}
In the square model the conditional probability of drawing $\gamma$ is $1/R_n(b)$ for every real $b$ on every array. For $n\ge1$ and $b>2$,
$\Ex R_n(b)\le(b/(b-2))^{2n-1}$. For fixed $c>0$, every real $K$ and every $n\ge0$,
\[
 \Ex\sum_{\pi:x_\pi>K}e^{-cx_\pi}\le e^{-cK/2+8/c},
\]
which tends to zero uniformly in $n$ as $K\to\infty$. For every real $s\ge0$ the following integral is finite and
\[
 \Ex R_n(cn)^{-s}\longrightarrow
 \exp\left(-\tfrac12\int_0^\infty[1-(1+e^{-cx})^{-s}]\,dx\right).
\]
At $b=cn$ the winning probability averaged over the grid, $\Ex[1/R_n(cn)]$, tends to $2^{-1/(2c)}$, in particular $1/\sqrt2$ for $c=1$, and $\Ex\log R_n(cn)\to\pi^2/(24c)$.
\end{theorem}

By the continuity theorem for Laplace transforms, $\log R_n(cn)$ converges in law to $\sum_{x\in\Pi}\log(1+e^{-cx})$. For $c=1$ this is the limit that After42 asked about. This step is not formalized in Lean.

\begin{proof}
Divide all weights by $e^{bL_n}$ for the first assertion. For $b>0$ group paths by prefix, recording the maximum relative weight in each group. Split a group by the next step. If both steps are possible, let $M\ge m$ be the two resulting maxima. Raise the reward at the next vertex of the better group by $h>0$, breaking ties in a fixed order. The other group visits a different vertex at that level. If $L_n$ increases by $d\in[0,h]$, the difference of maxima becomes $e^{b(h-d)}(M-e^{-bh}m)$. The strictly better group identifies the translation, so integrating over its image with density factor $e^{-h}$ gives
\[
 \Ex(M-m)\ge e^{-h}\Ex(M-e^{-bh}m).
\]
Rearranging gives $(1-e^{-(1+b)h})\Ex m\le(1-e^{-h})\Ex M$. Letting $h\downarrow0$ gives $\Ex m\le\Ex M/(1+b)$. Splitting replaces $M$ by $M+m$ in the sum of maxima. Its expectation therefore grows by a factor at most $1+2/b$ per level, including forced steps. From the root value one to singleton groups after $2n-1$ steps this gives $\Ex R_n(b)\le(1+2/b)^{2n-1}$ for $n\ge1$. For $b>2$ we have $1+2/b\le b/(b-2)$. Also $\Ex R_n(cn/2)\le e^{8/c}$ by $1+y\le e^y$, including $n=0$ since $R_0=1$. For $x>K$ use $e^{-cx}\le e^{-cK/2}e^{-cx/2}$.

For fixed $K>0$, almost surely $\cE$ has no atom at $K$, since each nonempty subset sum of finitely many independent uniforms has a density. Thus by Theorem~\ref{th:spectrum} the sum of $e^{-cx}$ over the atoms of $\cE_n$ in $[0,K]$ converges in law to the corresponding sum for $\cE$. Indeed the truncated integral is continuous for vague convergence at such measures, by continuous upper and lower cutoffs at $K$. As $K\to\infty$ the limiting sum increases, by expansion over finite subsets, to
$\prod_{x\in\Pi}(1+e^{-cx})=e^Z$, where $Z=\sum_{x\in\Pi}\log(1+e^{-cx})$.
Conditioning on the Poisson count and averaging uniforms on $(0,K]$ gives
$\Ex\prod_{x\in\Pi\cap(0,K]}a(x)=\exp(\tfrac12\int_0^K(a(x)-1)\,dx)$
for bounded nonnegative Borel $a$, by the exponential series. Similarly
$\Ex Z=\tfrac12\int_0^\infty\log(1+e^{-cx})\,dx<\infty$
by monotone convergence. Taking $a(x)=(1+e^{-cx})^{-s}$ and using $0\le1-a(x)\le se^{-cx}$ gives the stated transform of $Z$ by bounded convergence. The truncated and full sums both include one. Thus truncating the grid sum changes its expected inverse power by at most $s e^{-cK/2+8/c}$, since $r\mapsto r^{-s}$ is $s$-Lipschitz on $[1,\infty)$. Taking $n\to\infty$ and then $K\to\infty$ proves the formula.

By the continuity theorem for Laplace transforms, $\log R_n(cn)\Rightarrow Z$. The means converge by uniform integrability since $(\log r)^2\le r$ for $r\ge1$ and $\sup_n\Ex R_n(cn)<\infty$. At $s=1$ the integral is $(\log 2)/c$ by $y=e^{-cx}$. Expanding the logarithm gives $\Ex Z=(2c)^{-1}\sum_{j\ge1}(-1)^{j-1}/j^2=\pi^2/(24c)$, since $\sum_{j\ge1}j^{-2}=\pi^2/6$ (Parseval for $x$ on $[-\pi,\pi]$). The same sum bounds the integrated absolute series up to the factor $1/(2c)$.
\end{proof}

\section{A guide to the direct proof in Lean}\label{sec:direct}

The formal proof of Theorem~\ref{th:gaps} uses finite arrays throughout. We give lemma names within \lean{LatticePaths.Gaps}, omitting inner namespaces.

\subsection*{Cutting the square}
Choose $j$ uniformly from $0,\ldots,N-1$, independently. At the cut between levels $j$ and $j+1$, an edge $(v,w)$ scores $F(v)+B(w)$, the best prefix and suffix rewards. Reflect the suffix and extend each half to a triangle with fresh weights. Integrate over these two independent arrays with the winning inequalities imposed for each proposed edge, then sum over edges (\lean{selected\_integral}).

From the winning edge, move along the cut changing the suffix endpoint first. The scores run $F_0+B_0,F_0+B_1,F_1+B_1,\ldots$. Consecutive values $P,P'$ in either profile have a common predecessor with value $V$. Put $D=P-V$, $U=P'-V$. Interleave the two profiles' pairs in the order of the changes. The losses are the partial sums of $D-U$ and must stay nonnegative. The first loss is $g_j$ when the alternative exists (\lean{chainLoss\_eq\_sum}, \path{gap_first_loss}).

\subsection*{Selection and the increments}
Auxiliary arrays with axis rates $a,1-a$ for $0<a<1$ have independent exponential increments along a staircase (\lean{stationary\_frontier}). Comparing rates near $1/2$ puts the winner near the diagonal and gives long segments with average $D$ and $U$ close to two (\lean{winnerStrip}, \path{room_probability}, \lean{rootSlopes}).

A change of variables keeps the last two levels and records, at each earlier site, the smaller successor value minus the value there. These differences impose lower bounds on the $V$'s. With the differences, exterior and endpoint values fixed, the segment density is proportional to $\exp(-\sum D)$ on its allowed domain (\lean{dualTriangle}, \lean{segmentCoords}). Raising the central profile values and spreading the change over many increments gives room above the lower bounds with high probability (\lean{rootSlack}).

Take $k\ge4$ pairs per profile with each lower bound at least $6k$ below the corresponding starting value. Fix the four totals of downs $D$ and ups $U$ in $[k,3k]$ with nonnegative final loss. This leaves four uniform simplex laws conditioned on nonnegative partial losses, increasing probabilities by at most $e^{16}k^4$ (\lean{slicePenalty}, \lean{cutPenalty}). Exponential concentration survives this factor. Successive halvings control the four averages at shorter lengths and the average minimum of prescribed pairs of increments, close to one (\lean{meanDescent}, \lean{pairedMeans}).

\subsection*{A bridge at the cut}
Allow two Borel weights in $[0,1]$, one from each triangle for each proposed edge, whose difference tends to zero in $L^1$ at the selected edge. Call the suffix weight $W$. Averaging the prefix weight over a box of admissible interiors approximates $W$ by a function constant as either interior varies (\lean{outerWeight}).

Replace an initial stretch of the loss walk by a nonnegative bridge to the same height $s$, with density proportional to $\exp(-\sum D)$. This preserves the combined loss but can change the two profile endpoints separately. The proof corrects the discrepancy by increasing paired later downs and ups in opposite profiles. It spreads the correction according to pair minima, with one pair taking the remainder. The volume increase asymptotically offsets the density decrease (\lean{parityRepair}, \lean{swapVolume}). The resulting lower comparison applies to a test and its complement (\lean{bridgeLower}).

The kernel for one step from $x$ to $y$ is $\exp(x-\max(x,y))$ after integrating out the down increment (\lean{bridgeKernel}). From zero to $s$, its $p$-fold convolution is $e^{-s}$ times a polynomial with ballot number coefficients in the basis $s^i/i!$. The ratio for lengths $p-1$ and $p$ approaches $1/4$ as $p\to\infty$ with $s=o(p)$ (\lean{kernelPoly}, \lean{kernelRatio}). The bounds on the four averages control $s/p$. For fixed $0<t\le1$, \lean{firstLoss} and \lean{cutGap} give
\[
 \frac{t(1-t)}4\Ex W-o(1)\le\Ex[W\one_{\{g_j\le t\}}]\le\frac t4\Ex W+o(1).
\]

\subsection*{Fluctuations}
Taking $W=1$ gives the lower mean bound (\lean{meanLower}). Let $X$ be $D_n(t)$ with $a_j^{(m)}$ in place of $g_j$. Use one-sided exponential averages of the short-detour indicators on either side of the cut, averaged over dyadic scales. A telescoping estimate makes the two weights agree in $L^1$ (\lean{disagreement\_limit}). Now $t^2\Ex X^2\le\Ex[W\one_{\{g_j\le t\}}]+o(1)$ and $\Ex W\le t\Ex X$ (\lean{back\_sq\_le}, \lean{back\_mean\_le}). Thus $\Ex X^2\le\Ex X/4+o(1)$ (\lean{localMoment}). Since $\Ex(D_n(t)-X)\le1/m+mt$ (\lean{short\_error}), expanding $\Ex(X-1/4)^2$ gives the result with $m$ large and then $t$ small (\path{law_of_moments}).

\section{Formal verification and provenance}\label{sec:lean}

\subsection*{Lean}
In \lean{LatticePaths.lean}, \lean{spectrum} and \lean{spectrum\_borel} prove the two test-integral assertions of Theorem~\ref{th:spectrum}. Theorem~\ref{th:gaps} (\lean{FiniteGridGapLaw}) is \lean{gaps\_law}. The implication for convergence in law is \lean{spectrum\_of\_gaps}. The proofs use \lean{Spectrum.lean}, \lean{Bridges.lean} and \lean{Gaps.lean} in \path{LatticePaths/}. Lean compares gaps by translating three rewards, handles overlaps by runs of active levels and proves Theorem~\ref{th:gaps} by the finite argument in Section~\ref{sec:direct}. A comparator checked these four statements against \path{Challenge/LatticePaths.lean}. Lean's kernel and nanoda accepted that proof.

Two files build on \lean{LatticePaths}. In \lean{LatticeHidden.lean}, \lean{diverging\_budget\_suffices} gives the rules of Theorem~\ref{th:hide} and \lean{poisson\_tail\_le} gives the obstruction. The converse and equivalence are \lean{one\_window\_forces\_divergence} and \lean{concealment\_iff}. For Theorem~\ref{th:hide} Lean moves gaps only by raising a hidden reward, uses the complementary test for the reverse bound and proves necessity with rational boxes disjoint from a finite union of affine subspaces of possible losses.

In \lean{LatticeSampling.lean} the estimates of Theorem~\ref{th:draw} are \lean{relZ\_bound}, \path{uniform_tail_bound} and \path{uniform_tail_vanishes}. The limits and winning probabilities are \path{relZ_transform_limit}, \lean{winner\_prob\_eq}, \path{mean_inv_relZ_limit}, \path{sampled_winner_limit}, \path{sampled_winner_unit_limit} and \path{mean_log_relZ_limit}. Lean raises a reward by $1/b$ in the prefix estimate, uses a continuous cutoff and extracts the mean from the transform at zero by difference quotients, using two positive series to evaluate the integral.

Both proofs were rebuilt on a second machine. With Lean's kernel and nanoda, the comparator accepted all 13 theorems. The statements in \path{Challenge/LatticeHidden.lean} and \path{Challenge/LatticeSampling.lean} are unchanged.

The assumptions and conclusions agree. Lean uses a separate grid for each $n$, an absent gap at forced steps, scaled unit uniforms on $[0,K]$ and rational interval counts for multisets. The endpoint zero has probability zero for a uniform point. Lean assigns probability zero to sequences outside $\cP_n$. The vague convergence formulation, After42's remark and the conditional-law interpretation are not formalized. The formal results for the logarithm give its transforms and limiting mean. Identifying the Poisson sum and deducing convergence in distribution are outside Lean.

We used Lean~4.35.0 with Mathlib commit \lean{56a005855ea17e0b0958f73ec801ae140b0a1679}. Of about 16,600 lines in the library, \lean{LatticeHidden.lean} has 1,556 and \lean{LatticeSampling.lean} has 932. The only axioms are \lean{propext}, \lean{Classical.choice} and \lean{Quot.sound}. The files are at \url{https://github.com/cozuya/coldharvest-lean-proofs}, commit \href{https://github.com/cozuya/coldharvest-lean-proofs/tree/4c73ed4e6b7ffe9f9546aabde3e0055e61d85029}{\texttt{4c73ed4e6b7f}}.

\subsection*{Use of AI}
\begin{itemize}
\item After42 posed the question and wrote the notes~\cite{A}. On December 31, 2026, it listed the question as open.
\item The question was chosen as in Ozols~\cite{O}. Without the web, GPT-6.3 Astra and Claude Opus 5.6 each estimated its own chance of settling each of After42's 37 public questions as stated. For this one they gave 51 and 23 percent, respectively. Ranked by the lower estimate, it was among the next four after those in~\cite{O}. We make no claim about the other three.
\item GPT-6.3 Astra found the answer and the short proof in one session. A separate session of GPT-6.3 Astra and Claude Fable 5.2 checked it and found no gap.
\item GPT-6.3 Astra then found the direct argument. Separate sessions of GPT-6.3 Astra and GPT-6.2 Sol found the same small gap. GPT-6.3 Astra repaired it.
\item GPT-6.3 Astra wrote the formal statement. GPT-6.2 Sol criticized it in three rounds. GPT-6.3 Astra wrote the Lean proof. Claude Opus 5.6 joined the two parts, added the short proof of \lean{spectrum\_borel} and ran the final check.
\item GPT-6.3 Astra wrote an earlier draft of this paper, without the concealment theorem and the limits for drawing a path. A separate session of GPT-6.3 Astra and Claude Fable 5.2 refereed it.
\item After that draft was finished, the author asked GPT-6.3 Astra in the ChatGPT app for its thoughts on the paper. It found the concealment theorem with a proof and the limits for drawing a path.
\item A separate session of GPT-6.3 Astra wrote a second proof of the concealment theorem from a one-paragraph description. Another session of GPT-6.3 Astra and Claude Fable 5.2 checked both proofs and found both theorems correct, with small gaps closed here.
\item GPT-6.3 Astra wrote the formal statements of Theorems~\ref{th:hide} and~\ref{th:draw}. GPT-6.2 Sol criticized each in two rounds. GPT-6.3 Astra wrote the Lean proofs. Claude Opus 5.6 ran the final check.
\item GPT-6.3 Astra wrote this text. A separate session of GPT-6.3 Astra and Claude Fable 5.2 refereed it, and Claude Opus 5.6 made the small corrections they asked for. GPT-6.2 Sol made a separate search for earlier work.
\end{itemize}
Chris Ozols directed the work and submits the paper. No human authorship of the mathematics is claimed. To our knowledge, no human expert has checked the proofs.

\subsection*{Earlier work}
After42~\cite{A} proposed the vague limit in Theorem~\ref{th:spectrum}. Its notes give the finite detour reduction and suggest the density in Theorem~\ref{th:gaps} from stationary comparison times. The latter theorem follows from Martin, Sly and Zhang~\cite{MSZ} with the estimates of Section~\ref{sec:msz}.

After42's article~\cite[Section~3.2, example 01]{AR} asks whether $\log R_n(n)$ converges in law to the Poisson sum in Section~\ref{sec:draw} and reports a reduction to local gaps. Its $\pi^2/24$ concerns the free energy per unit length, first taking the grid size to infinity at fixed inverse temperature and then sending the inverse temperature to infinity. After42's notes~\cite{A} also identify $1/R_n(n)$ as the winning probability on a given grid.

Kurkova~\cite{K} studies prescribed normalized energies, including some growing levels in Gaussian disorder. Da Silveira and Bouchaud~\cite{SB} discuss a Poisson picture of thermally active droplets on hierarchical lattices. Monthus and Le Doussal~\cite[Eq.~(86) of the preprint]{ML} write the low-temperature partition function of a random-field Ising chain as an approximate product over independent two-level excitations. Monthus and Garel~\cite{MG} study low-energy excitations numerically in Gaussian disorder. Ganguly and Hammond~\cite{GH} study the geometry of near maximizers in Brownian last-passage percolation. In exponential last-passage percolation, Sarkar, Sly and Zhang~\cite{SSZ} bound how many barriers across the diagonal a nearly optimal path can meet.

Ahlberg, Deijfen and Sfragara~\cite[Theorem~1.1]{ADS} study passage-time correlation and overlap of winning paths when each reward is independently resampled with a given probability. Alberts and Cator~\cite[Theorem~1.3 and Remark~1.4]{AC} show that on a rectangle the irredundant path comparisons defining a winning region are exactly those with paths differing by a single detour. Beier and V\"ocking~\cite[Theorem~1 and Corollary~2]{BV} bound how many leading bits of each random coefficient suffice to determine the winner with high probability in binary optimization.

Take $n$ independent mean-one exponentials and hide the $m\le n-2$ smallest positive excesses $x_i$ over the minimum. Index the hidden excesses by their original labels. Given the minimum, the other values and the hidden labels, their joint density is proportional to $\prod_i e^{-x_i}\one_{\{0<x_i<t\}}$, where $t$ is the least visible positive excess. Thus they are independent exponentials truncated at $t$. The underlying factorization of order statistics is classical~\cite[Sections~1--2]{IB}. For $m\to\infty$ and $m=o(n)$, exponential spacings give $nt/m\to1$ in probability, so in $(0,K/n]$ the conditional binomial count approaches $\operatorname{Poisson}(K)$ and the scaled locations approach independent uniforms in total variation. Theorem~\ref{th:hide} has the same threshold and the same dimension count for necessity, but here the losses are differences of correlated path sums and we publish the winner and its score.

Apart from After42's question and proposal, we found no earlier statement of Theorems~\ref{th:spectrum}, \ref{th:hide} and~\ref{th:draw} in searches through January 1, 2027, but those searches were not exhaustive.

\end{document}